\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,hyperref,microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newcommand{\Z}{\mathbb Z}

\newcommand{\lcm}{\operatorname{lcm}}
\title{Prime-Power Divisibility of the Jacobian Index of Very General Principally Polarized Abelian Varieties}
\author{requirebuzz}
\date{}
\begin{document}\maketitle
\begin{abstract}
For a very general complex principally polarized abelian variety of dimension $g\ge4$, we prove that its Jacobian index is divisible by $\lcm(1,\dots,\lfloor g/2\rfloor)$. This strengthens the known product-of-primes bound, giving divisibility by $12$ already in dimensions eight and nine. We also obtain the corresponding lower divisibility in arbitrary codimension. The argument applies Li's integral scalar obstruction to the complete-graph matroidal family; both the obstruction and the family's existence are cited inputs.
\end{abstract}

For a complex principally polarized abelian variety $(A,\theta)$ of dimension $g$, let $s_J(A)$ be the positive generator of the ideal of integers $s$ for which $[s]_A$ factors through a finite product of Jacobians of smooth projective connected curves. Let $m_k(A)$ be the order of $\theta^k/k!$ modulo integral algebraic classes, allowing signed cycles, and write $m(A)=m_{g-1}(A)$. The divided powers are integral by expansion in a symplectic basis, and intersection of $k$ theta divisors shows $m_k(A)\mid k!$. Put $L_d=\lcm(1,\ldots,d)$ for $d\ge1$.
\begin{theorem}\label{main}
For very general $A$ of dimension $g\ge4$,
\[
 L_{\lfloor g/2\rfloor}\mid s_J(A)\mid m(A)\mid (g-1)!.
\]
For $1\le k<g$ on a very general $A$, one also has
\[
 L_{\lfloor(k+1)/2\rfloor}\mid m_k(A)\mid k!.
\]
In dimensions eight and nine, in particular, $12\mid s_J(A)$. If $A\times B$ is isogenous to a product of Jacobians, the kernel exponent of any such isogeny in either direction is divisible by $L_{\lfloor g/2\rfloor}$.
\end{theorem}

\section{Specialization of a prescribed class}
The polarization identifies the mixed part of degree-two integral homology on $A\times A$ with homomorphisms between the first homology lattices; choose the sign so that the mixed component from the diagonal of the minimal curve class is the identity. For a curve mapped to both factors, the mixed component is $fh^\dagger$, where $f,h:JC\to A$ are the induced homomorphisms and $\dagger$ denotes the polarized adjoint. This follows from the Abel curve and the symplectic pairing; it holds integrally, including at two. Subtracting pushforwards under the two projections onto the axes removes the pure terms. Thus $[s]_A$ factors through Jacobians exactly when the integral one-cycle class with mixed entry $s\,\mathrm{id}$ and pure parts zero is algebraic (compare \cite[Lemma 1.2]{li}). Pushing a multiple of the minimal class along the diagonal gives $s_J(A)\mid m(A)$.

For a fixed integer $s$, the specified mixed class is flat on the square of the universal family over a fine connected level cover of the moduli space. Algebraicity is a countable union of closed loci, obtained from the proper relative Hilbert schemes for each finite list of positive and negative summands. On connected components, cycle classes agree with the flat section on all fibers if they agree on one, by cycle-class compatibility with flat specialization. Discard the proper images for all $s$ at once, using that the level map is finite. On the resulting very general locus, every scalar that occurs there also occurs on every principally polarized $g$-fold. The same argument applies to $\theta^k/k!$ in each codimension (compare \cite[Lemma 3.1]{li}). In particular, the family that will detect a scalar need not dominate the moduli space.

\section{The complete-graph lattice}
Orient $K_{g+1}$ on $0,\ldots,g$ and use the vectors $e_i-e_j$ with $e_0=0$. For an edge set $I$, let $\pi(I)$ be the partition into connected components. Its saturated span in $\Z^g$ is
\[
 L(\pi(I))=\ker\left(\Z^g\longrightarrow
 \bigoplus_{\substack{B\in\pi(I)\\0\notin B}}\Z[B]\right),
\]
where $e_i$ maps to its nonbase block or to zero. Differences along tree paths generate the zero-sum lattice in each nonbase block and every coordinate in the base block. In particular spanning forests work over every field; the graphic matroid is regular. By \cite[(2.10), Definitions 2.14--2.15 and Lemma 2.17]{egs}, these lattices are the weight-zero diagram on nonempty edge sets of an algebraic principally polarized family with unipotent local monodromy and a simple normal crossing filling at a zero-stratum.

Fix a prime $p$ and set $R=\Z_p$. If multiplication by $s$ factors through Jacobians on a very general fiber, the scalar descent lemma of Li \cite[Lemma 3.2]{li} supplies a derived arrow from continuous cochains of the saturated weight-zero diagram $U\otimes R$ to $(U\otimes R)[-1]$, inducing multiplication by $s$ in the linear cohomology in degree one. Precompose with the normalized positive integer-valued polynomial cochains $E_d$, of degree at most $d$, so these cochains vanish on the zero lattice. Order partitions by coarsening, and send a nondiscrete partition to the nonempty edge set of all its within-block pairs. The restriction is exact and its lattice diagram is $L\otimes R$. Extension by zero at the discrete partition is exact and restores precisely $E_d(L\otimes R)$ and $(L\otimes R)[-1]$, since both have zero value there. This gives precisely the input of Li's integral coefficient test \cite[Theorem 2.4]{li}, with $n=g$ and $d=\lfloor g/2\rfloor$, hence $s\in L_dR$. Every integer occurring on a very general principally polarized $g$-fold occurs on this family by specialization. Since the conclusion holds at every prime, it gives the first divisibility of Theorem~\ref{main}.

\begin{proposition}
For a family satisfying the hypotheses of Li's scalar descent lemma, suppose its saturated weight-zero diagram, after restriction along a functor from the nondiscrete partitions of $n+1$ letters, has the complete-graph partition lattice as a diagram direct summand, where $n\ge4$. Then every factorization scalar on a very general fiber is divisible by $L_{\lfloor n/2\rfloor}$. With a direct summand over $\Z_p$, the corresponding $p$-part divides the scalar.
\end{proposition}
Precompose the restricted cochain map with the cochains of the inclusion and postcompose with the projection. Its action on linear cohomology remains the same scalar. The extension and denominator test then apply exactly as above. In particular, over $\Z_2$ at $n=8$, the final denominator relation in Li's proof is $4H\big(\binom z4\big)=-s$. Its reduction forces $s=0$ modulo four. This is reduction of coefficients of integral binomial-basis cochains and their maps, not an identification with polynomial functions on $\Z/4$. For instance $\binom z4$ takes different values modulo four at $z=0$ and $z=4$.

\section{Codimension and isogenies}
Specialize the multiple $m_k(A)\theta^k/k!$ to the product of a very general $(k+1)$-fold and a complementary principally polarized abelian variety with the product polarization. Refined pullback by the first factor at a point of the second sends the class to exactly that multiple of the minimal curve class on the first factor. The first divisibility gives the codimension claim (it is automatic when $k+1<4$). An isogeny with kernel exponent $e$ admits a reverse homomorphism with both compositions equal to multiplication by $e$, by factoring multiplication through the quotient. Restrict to $A$ and project back to obtain a factorization of $[e]_A$ through the product of Jacobians.

\section{Scope and relation to earlier bounds}
The existence of the family and Li's integral transfer and scalar test are existing results, not new claims of this note. The new application is the integral complete-graph partition restriction to very general principally polarized varieties. The earlier bound in \cite[Corollary 5.8]{a} is the squarefree product of primes at most $g/2$. The lower bounds agree whenever the lcm is squarefree. The present argument sees higher prime powers, but provides neither an upper construction at the lcm nor an equality of the two indices.

\noindent AI tools used: ChatGPT
\end{document}